\documentclass[11pt,a4paper,reqno]{amsart}
\usepackage[T1]{fontenc}
\usepackage{booktabs,lmodern,amsmath,amssymb,mathtools}
\usepackage[expansion=false]{microtype}
\usepackage[a4paper,left=28mm,right=28mm,top=27mm,bottom=28mm,headheight=14pt]{geometry}
\usepackage[dvipsnames]{xcolor}
\usepackage{tikz}
\usetikzlibrary{arrows.meta,positioning}
\definecolor{citeblue}{RGB}{0,62,168}
\definecolor{linkred}{RGB}{168,24,36}
\definecolor{urlgreen}{RGB}{0,104,74}
\usepackage[colorlinks=true,citecolor=citeblue,linkcolor=linkred,urlcolor=urlgreen,bookmarksnumbered=true,bookmarksdepth=2,pdflang={en}]{hyperref}
\author[S. Pineda Montoya]{Santiago Pineda Montoya}
\address{Independent researcher, Colombia}
\author[V. Men{\dj}u\v{s}i\'c]{Vedran Men{\dj}u\v{s}i\'c}
\address{Independent researcher, Croatia}
\newtheorem{introtheorem}{Theorem}

\newtheorem{introcorollary}[introtheorem]{Corollary}

\numberwithin{equation}{section}
\allowdisplaybreaks[1]
\newcommand{\Z}{\mathbb Z}
\newcommand{\F}{\mathbb F}
\newcommand{\x}{\mathbf x}
\newcommand{\HH}{H_{m,n,r}}
\title[Signed multinomial sums]{Signed multinomial sums and the parity of their polynomial quotients}
\date{December 29, 2026}
\hypersetup{pdftitle={Signed multinomial sums and the parity of their polynomial quotients},pdfauthor={Santiago Pineda Montoya and Vedran Men{\dj}u\v{s}i\'c}}
\begin{document}
\begin{abstract}
We give a polynomial refinement of Guo's conjecture on signed powers of multinomial coefficients. After all coordinates except the first are marked, a weighted sum of length $n$ is divisible by $n$ coefficientwise. Its quotient modulo two depends on the marks only through their sum. For odd powers it is a single binomial power. For positive even powers a second factor records the largest power of two dividing $n$. The proof uses a transposition of two residues at roots of unity and the first derivative at $-1$.
\end{abstract}
\maketitle
\tableofcontents

\section{Introduction}
For integers $m,n\ge1$ and $r\ge0$, define
\[
 M_{m,k}^{(r)}=\sum_{|\mathbf a|=k}\binom{k}{\mathbf a}^{r},\qquad
 S_{m,n,r}=\sum_{k=0}^{n-1}(-1)^{rk}\big((m+1)k+m\big)M_{m,k}^{(r)}.
\]
Here $\mathbf a=(a_1,\ldots,a_m)$ ranges over nonnegative integer vectors of sum $|\mathbf a|$, and $\binom{k}{\mathbf a}=k!/\prod_i a_i!$ for $|\mathbf a|=k$. In particular the zeroth power is always one.
Guo \cite[Conjecture 4.2, (4.8)]{Guo} asked whether $mn$ divides $S_{m,n,r}$. His Proposition 4.3 gives the cases $m=1$, $r=0,1$ and the pairs $(m,r)=(2,2),(2,3),(3,2)$. The case $m=2$ is his Conjecture 4.1, for which Kang \cite{Kang} gave a root-of-unity proof. We use Kang's triangular phase. The extra information comes from preserving the last $m-1$ coordinates and differentiating before reducing modulo two.

Let $x_2,\ldots,x_m$ be independent indeterminates, put $\mathbf a'=(a_2,\ldots,a_m)$, write $\x^{\mathbf a'}=\prod_{i=2}^m x_i^{a_i}$ and set $X=\sum_{i=2}^m x_i$. Empty products and sums are $1$ and $0$, respectively. Consider
\begin{equation}\label{Hdef}
 \HH(\x)=\frac1n\sum_{k=0}^{n-1}(-1)^{rk}
 \sum_{|\mathbf a|=k}(k+a_1+1)\binom{k}{\mathbf a}^r\x^{\mathbf a'}.
\end{equation}
A monomial fixes the last $m-1$ coordinates. We call the resulting sum a fiber. For every $m$ the normalization is the same.

\subsection*{Main results}
\begin{introtheorem}[Integral fibers]\label{A}
For all $m,n\ge1$, $r\ge0$, one has
\[
 \HH\in\Z[x_2,\ldots,x_m],\qquad \HH(\mathbf1)=S_{m,n,r}/(mn).
\]
For $r=0$ the coefficient of a monomial of total degree $B<n$ is $n-B$. For $r=1$ the entire polynomial equals
\[
 H_{m,n,1}=(-1)^{n-1}(1+X)^{n-1}.
\]
\end{introtheorem}
See \hyperref[sec:cyclo]{Section~\ref*{sec:cyclo}} for the proof, including a Gaussian lift for each positive power.

\begin{introtheorem}[All coefficient parities]\label{B}
Let $d$ be the largest power of two dividing $n\ge1$. For $m\ge1$ and $r\ge1$, in $\F_2[x_2,\ldots,x_m]$ one has
\[
 \HH(\x)\equiv
 \begin{cases}
 (1+X)^{n-1},&r\text{ odd},\\
 X^{d-1}(1+X)^{n-d},&r\text{ even}.
 \end{cases}
\]
A zeroth power denotes the constant polynomial one.
\end{introtheorem}
The proof in \hyperref[sec:binary]{Section~\ref*{sec:binary}} separates the odd part of the length from its power of two. In particular the reduction is independent of the magnitude of the positive exponent within each parity.

\begin{introcorollary}[The numerical quotient]\label{C}
For integers $m,n\ge1$, put $Q_{m,n,r}=S_{m,n,r}/(mn)$. Then $Q_{m,n,0}=\binom{m+n-1}m$. For positive $r$ the complete criterion is
\[
\begin{array}{ccl}
m&r&Q_{m,n,r}\text{ odd precisely for}\\\midrule
\text{even}&\text{odd}&n=1\\
\text{even}&\text{even}&n\text{ a power of two}\\
\text{odd}&\text{odd}&\text{every } n\\
\text{odd}&\text{even}&n\text{ odd}.
\end{array}
\]
In particular $4n\mid S_{2,n,2s+1}$ for $n>1$ and $s\ge0$.
\end{introcorollary}
This last divisibility is Guo's prediction following (4.6) of \cite{Guo}. The specialization $m=2,r=4$ concerns the first of the two integrality assertions at the end of Sun's Conjecture~3.5 \cite{ZWS}. It does not address the different polynomial at $-9$. We give the details in \hyperref[sec:app]{Section~\ref*{sec:app}}.

\section{Proof strategy and dependencies}
The diagonal specialization can lose the parity of entire families of monomials. We therefore retain the marks throughout both the transposition argument and the derivative calculation.
\begin{center}
\begin{tikzpicture}[font=\small,>=Stealth,every node/.style={align=center,draw,rounded corners=2pt,inner sep=5pt},
 ext/.style={dashed,draw=citeblue}, main/.style={thick,fill=black!6}]
\node[ext] (k) at (-3.1,0) {Phase from \cite{Kang}};
\node (g) at (3.1,0) {Gaussian evaluation \eqref{lucas}};
\node (t) at (-3.1,-1.35) {Transposition \eqref{swap}};
\node (z) at (3.1,-1.35) {Powers zero and one\\\eqref{low}};
\node[main] (a) at (0,-2.7) {Theorem~\ref{A}};
\node (d) at (-3.1,-4.15) {Derivative \eqref{der}\\and descent \eqref{rec}};
\node (o) at (3.1,-4.15) {Odd lengths \eqref{base}};
\node[main] (b) at (0,-5.55) {Theorem~\ref{B}};
\node[main] (c) at (0,-6.75) {Corollary~\ref{C}};
\foreach \i/\j in {k/t,g/t,t/a,z/a,a/d,a/o,d/b,o/b,b/c}
 \draw[->] (\i)--(\j);

\end{tikzpicture}
\end{center}
The dashed box credits the motivating binary construction. We establish the polynomial identities directly. Thin boxes are proof steps, shaded boxes are main statements, and arrows indicate use. The derivative uses the Gaussian evaluation and the integral quotient, and the odd case uses only \eqref{Hdef} and reduction in characteristic two.

\section{Cyclotomic cancellation with fixed coordinates}\label{sec:cyclo}
Summing the weights $k+a_i+1$ over $i$ gives $(m+1)k+m$. At $\x=\mathbf1$ symmetry equates all $m$ weighted sums, proving the specialization of Theorem~\ref{A}.
For fixed tail $\mathbf a'$ of sum $B<n$ put $j=a_1$. At $r=0$ summing $2j+B+1$ from $0$ to $n-1-B$ gives $n(n-B)$. At $r=1$ the multinomial theorem gives the sum at fixed $k$ before division by $n$ as
\begin{equation}\label{low}
 (-1)^k\big((k+1)(1+X)^k+k(1+X)^{k-1}\big).
\end{equation}
The second term, taken as zero at $k=0$, follows by marking and differentiating the first coordinate. It cancels the first term at $k-1$. This proves both evaluations. To handle arbitrary positive powers we deform the summand.

Write $[h]_q=(1-q^h)/(1-q)$ for $h\ge1$. Set $T(k)=k(k+1)/2$, and let $G(k;\mathbf a;q)$ be the Gaussian multinomial. It is the product of the successive Gaussian binomial coefficients for splitting off the $a_i$ from $k$. In particular $G\in\Z[q]$, $G(1)=\binom{k}{\mathbf a}$ and $G(q)=q^D G(1/q)$ with $D=\sum_{i<j}a_i a_j$. Indeed the Gaussian binomial recurrence is
\[
 \genfrac{[}{]}{0pt}{}{k}{j}_q=\genfrac{[}{]}{0pt}{}{k-1}{j}_q+q^{k-j}\genfrac{[}{]}{0pt}{}{k-1}{j-1}_q.
\]
Here the endpoint coefficients are one and out-of-range coefficients vanish. This recurrence follows by putting the two summands over a common denominator. Induction gives integrality and the specialization at one. Applying $1-q^{-i}=-q^{-i}(1-q^i)$ gives the stated reciprocity since $T(k)-\sum_iT(a_i)=D$. We use the quotient $(q;q)_k/\prod(q;q)_{a_i}$, where $(q;q)_h=\prod_{i=1}^h(1-q^i)$.

For $r\ge1$ define the Laurent polynomial
\begin{equation}\label{deform}
 P_{m,n,r}(q;\x)=\sum_{k=0}^{n-1}\sum_{|\mathbf a|=k}
 (-1)^{rk} q^{n-1-k-rT(k)}G(k;\mathbf a;q)^r [k+a_1+1]_q\,\x^{\mathbf a'} .
\end{equation}
We also use the same polynomial with $a_2,\ldots,a_m$ held fixed. By definition
\[
 P_{m,n,r}(1;\x)=n\HH(\x),
\]
where the marks remain formal.

Take $d>1$ dividing $n$, say $n=Nd$, and a primitive $d$th root $\zeta$. Write $a_i=dv_i+b_i$, $k=du+s$, $0\le b_i,s<d$. The Gaussian multinomial at $\zeta$ vanishes unless $\sum b_i=s$, in which case
\begin{equation}\label{lucas}
 G(k;\mathbf a;\zeta)=\binom{u}{v_1,\ldots,v_m}
 \frac{(\zeta;\zeta)_s}{\prod_i(\zeta;\zeta)_{b_i}}.
\end{equation}
Indeed in the Gaussian quotient the zero order is $u-\sum v_i$. When it is zero the factors whose exponents are divisible by $d$ have ratio tending to the displayed ordinary multinomial, since $(1-q^{di})/(1-q^d)$ tends to $i$. Each complete block of the other factors has product $\prod_{i=1}^{d-1}(1-\zeta^i)$, and these blocks cancel. The residual factors give \eqref{lucas}. This also proves the formula in even order.

Fix a coarse vector $(v_1,\ldots,v_m)$ with $u=\sum v_i<N$ and fix $b_2,\ldots,b_m$. Write $c=d-1-s$. The admissible remaining pair satisfies $b_1+c=d-1-\sum_{i=2}^mb_i$. Each pair occurs once in the block. The phase identity is
\[
 (-1)^k\zeta^{-T(k)}=(-1)^u(-1)^s\zeta^{-T(s)}.
\]
For odd $d$, $T(du+s)-T(s)=du(du+2s+1)/2$ is a multiple of $d$, and $(-1)^{du}=(-1)^u$. For even $d$, the same power of $\zeta$ is $(-1)^u$ and $(-1)^{du}=1$. Furthermore
\[
 (-1)^s\zeta^{-T(s)}(\zeta;\zeta)_s=
 \prod_{i=1}^s(1-\zeta^{-i})=\frac{(\zeta;\zeta)_{d-1}}{(\zeta;\zeta)_c}.
\]
Thus the signed Gaussian part in \eqref{deform}, apart from a fixed coarse factor, is the $r$th power of
\[
 \frac{(\zeta;\zeta)_{d-1}}
 {(\zeta;\zeta)_c\prod_i(\zeta;\zeta)_{b_i}} .
\]
It is symmetric in $c,b_1$. The monomial in the marks stays fixed. The remaining factor is
\begin{equation}\label{swap}
 \zeta^{n-1-k}[k+a_1+1]_\zeta=(\zeta^c-\zeta^{b_1})/(1-\zeta).
\end{equation}
Its sign changes under that same transposition. Hence the fixed-coordinate polynomial, and therefore the whole polynomial, vanishes at every nontrivial $n$th root. Multiplying by a monomial clears all negative exponents. The monic polynomial $[n]_q$ has simple roots, so integer polynomial division proves divisibility by $[n]_q$ in $\Z[q,q^{-1}]$. At $n=1$ the divisor is 1.

Evaluating the integral Laurent quotient at one proves Theorem~\ref{A}, since $[n]_1=n$. For clarity, the higher arity integrality also follows from the binary \emph{marked} identity. For $m\ge2$ and $B=|\mathbf a'|<n$, splitting off the last $m-1$ coordinates gives
\[
 [\x^{\mathbf a'}]H_{m,n,r}=\binom B{\mathbf a'}^r[x^B]H_{2,n,r}(x).
\]
Indeed $\binom k{\mathbf a}=\binom kB\binom B{\mathbf a'}$ and the weight is $2k-B+1$. The same factorization holds in \eqref{deform} with Gaussian coefficients. This reduction requires the individual binary coefficients, which are lost in the numerical specialization.

As a further consequence, if $0\le b<n$ and $R\in\Z[Y]$, then
\begin{equation}\label{pol}
 \sum_{j=0}^{n-1-b}(2j+b+1-n)R\left((-1)^j\binom{b+j}{b}\right)
 \equiv0\pmod n.
\end{equation}
For $R(Y)=Y^r$ the coefficient of $x_2^b$ in $nH_{2,n,r}$ differs from the indicated sum by a constant sign $(-1)^{rb}$ and terms divisible by $n$. The case $r=0$ also follows from the arithmetic progression above. Linearity gives \eqref{pol}.

\section{Descent at the second root of unity}\label{sec:binary}
For $r\ge2$ and $n=2N$, we show the exact integer identity
\begin{equation}\label{der}
 \partial_qP_{m,2N,r}(-1;\x)=(r+X)P_{m,N,r}(1;\x^2).
\end{equation}
Here $\x^2$ means the list of squared marks. Put $k=2u+s$, $a_i=2v_i+b_i$, $s,b_i\in\{0,1\}$. Terms with a carry have $G(-1)=0$ by \eqref{lucas}; their first derivative also vanishes after taking the power $r\ge2$. For each coarse vector let $v=v_1$ and $g=\binom{u}{v_1,\ldots,v_m}$. The surviving possibilities are $s=0,\mathbf b=0$ and $s=1,\mathbf b=\mathbf e_i$ for $i=1,\ldots,m$. In every case $G(-1)=g$. The degree $D$ is even, and reciprocity gives $G'(-1)=-Dg/2$. Indeed differentiating $G(q)=q^D G(1/q)$ at $-1$ gives twice this derivative equal to $-Dg$. Similarly $[L]'(-1)=-(L-1)/2$ if $L$ is odd, while $[L]'(-1)=L/2$ if $L$ is even, directly from the geometric series.

Put $A(s)=2N-1-k-rT(k)$, $L=k+a_1+1$, and $E=A(s)+rD/2+(L-1)/2$ for odd $L$. After taking out the common signed factor $(-1)^{ru}g^r\prod_{i>1}x_i^{2v_i}$, the three cases give the following derivatives.
\[
\begin{array}{ccll}
s&\mathbf b & L & \text{contribution}\\\midrule
0&0&2u+2v+1 &E_0\\
1&\mathbf e_1&2u+2v+3&-E_1\\
1&\mathbf e_i,\ i>1&2(u+v+1)&x_i(u+v+1)
\end{array}
\]
To see the signs, the surviving phase at $-1$, including $q^{2N-1-k}$, is $-(-1)^{ru}$ for $s=0$ and $+(-1)^{ru}$ for $s=1$. For an odd $L$ the derivative of the monomial is its value times $-A(s)$, that of $G^r$ is its value times $-rD/2$, and that of the last factor is $-(L-1)/2$. This gives $-E$ times the phase. For even $L$ only $[L]'$ contributes. In the first two rows $D_1-D_0=2(u-v)$ and $T(2u+1)-T(2u)=2u+1$. Consequently
\[
 E_0-E_1=1+r(2u+1)-r(u-v)-1=r(u+v+1).
\]
Adding the other $m-1$ contributions gives $(r+X)(u+v+1)$. Summing over all coarse vectors gives \eqref{der}, since their weight in the shorter sum is $u+v+1$.

Let $U(q;\x)=P_{m,2N,r}(q;\x)/[2N]_q$. The geometric series gives $[2N]'(-1)=N$. Differentiating $P=[2N]_qU$ at $-1$ and using \eqref{der} gives $U(-1;\x)=(r+X)H_{m,N,r}(\x^2)$. The integral Laurent polynomial $U$ has congruent values at $1$ and $-1$ modulo two, even for its negative powers. Hence
\begin{equation}\label{rec}
 H_{m,2N,r}(\x)\equiv(r+X)H_{m,N,r}(\x^2)\pmod2\qquad(r\ge2).
\end{equation}

\subsection{The odd part of the length}
Suppose $n=2L+1$. The denominator is odd and for positive $r$ both the sign and the exponent of a multinomial can be suppressed modulo two. In characteristic two, expanding
\[
 (y+X)^k=\prod_{\ell\,:\,\text{bit }\ell\text{ of } k\text{ is }1}
 \big(y^{2^\ell}+x_2^{2^\ell}+\cdots+x_m^{2^\ell}\big)
\]
assigns each bit to a single coordinate. The monomial coefficient is one precisely for such assignments, since its exponents recover the assignment. The weight $k+a_1+1$ remains odd precisely when $k$ and $a_1$ have the same parity. For $k=2j$ all assignments survive. For $k=2j+1$ the lowest bit must be assigned to $y$. After putting $y=1$ the resulting contributions are both $(1+X)^{2j}$. Pairing consecutive indices leaves only $k=2L$. We have proved
\begin{equation}\label{base}
 H_{m,2L+1,r}(\x)\equiv(1+X)^{2L}\pmod2.
\end{equation}
Write $n=2^e u$ with $u$ odd and $d=2^e$. In $\F_2[\x]$ the sum of the $2^i$-th powers of the marks is $X^{2^i}$. Iterating \eqref{rec} and applying \eqref{base} gives
\[
 \HH\equiv\prod_{i=0}^{e-1}(r+X^{2^i})(1+X^d)^{u-1}
 =(r+X)^{d-1}(1+X)^{n-d}.
\]
The exponent $d-1$ is the sum of the powers $2^i$ for $i<e$. This proves Theorem~\ref{B} for $r\ge2$. The case $r=1$ follows from \eqref{low}.

\section{Specializations and examples}\label{sec:app}
At $\x=\mathbf1$ we have $X=m-1$. For odd $r$ the parity is $m^{n-1}\bmod 2$. For positive even $r$ it is $(m-1)^{d-1}m^{n-d}\bmod2$. When $m$ is even, the latter is one precisely if $n=d$. For odd $m$ it is one precisely if $d=1$. For $r=0$ the generating function for the tail weights of Theorem~\ref{A} gives
\[
 \sum_{n\ge1}H_{m,n,0}(\mathbf1)z^{n-1}
 =(1-z)^{-(m-1)}\sum_{j\ge1}jz^{j-1}=(1-z)^{-m-1}.
\]
Taking the coefficient of $z^{n-1}$ proves the last required formula for Corollary~\ref{C}. For $m=2$ its odd-power conclusion supplies a second factor of two in addition to the divisor $2n$.

In Sun's notation \cite[Conjecture~3.5]{ZWS}, $S_k(1)=\sum_{j=0}^k\binom{k}j^4=M_{2,k}^{(4)}$. Thus his first integrality assertion follows at $Q_{2,n,4}$ and is already covered by \cite{Kang}. Its quotient is odd precisely at powers of two. Our earlier work \cite[Theorem~C]{PM} studies the same fourth powers. For $t\ne0$, writing $x=a_1$, $y=a_2$ in that notation gives
\[
 L_t(n)=\sum_{\substack{x,y\ge0\\ x+y<n}}\binom{x+y}x^4 t^{-1-y}(2x+y+1)
 =n t^{-1}H_{2,n,4}(t^{-1}).
\]
The dilation statements there concern specified $p$-adic units. Theorem~\ref{B} treats each coefficient before selecting a unit.

For $m=2$, $n=6$, write $x=x_2$. Direct summation gives
\begin{align*}
 H_{2,6,2}&=6+75x+200x^2+150x^3+30x^4+x^5,\\
 H_{2,6,3}&=-1-145x-1270x^2-1270x^3-145x^4-x^5.
\end{align*}
For instance the coefficient at $x^4$ in the first line is $(5+7\cdot25)/6=30$. The two reductions are $x(1+x)^4$ and $(1+x)^5$, although both values at one are even. The restriction to positive powers matters. At $n=2,m=2,r=0$ the quotient polynomial is $2+x$, while at $n=3,m=2,r=0$ it is $3+2x+x^2$. For a distinction in the scalar quotient, $Q_{2,4,0}=10$ is even whereas $Q_{2,4,2}$ is odd.

\subsection*{Scope}
The parity law decides the occurrence of an additional factor of two. Higher valuations of the even coefficients are left open. The binary divisibility and the triangular phase have the antecedent in \cite{Kang}. Our assertions concern the marked polynomial and its reduction. We do not assert priority for every numerical consequence.

\section{Code and reproducibility}
Our Zenodo supplement~\cite{Code} (\href{https://doi.org/10.5281/zenodo.25774925}{10.5281/zenodo.25774925}) contains the code in \texttt{N16/code}.

The proofs are symbolic. The accompanying Python programs \texttt{verify.py} and \texttt{local\_tests.py} use exact integers. Binomial convolution tests $24\,960$ scalar quotients for $m\le16$, $n\le120$ and $0\le r\le12$. Enumeration of compositions tests $61\,978$ coefficients for $m\le4$, $n\le19$, $0\le r\le6$. Gaussian multiplication checks $144$ Laurent polynomials and $48$ derivatives at $-1$. The independent program \texttt{extra.py} checks $77\,652$ binary coefficients modulo $2n$ at selected lengths up to $1024$. The optional CUDA C++ program \texttt{gpu/residues.cu} at the archive root tests \eqref{pol} for monomials of degrees $1$ to $12$, $1\le n\le160$ and all $0\le b<n$ by Pascal addition. Its $154\,560$ residues agree with a host replay.

\section*{Provenance statement}
The manuscript draws on the authors' research material. OpenAI tools assisted with derivations, mathematical checks, writing and code. The computations are supplementary. No formal verification or independent human review of this version is claimed.

\end{document}